\pdfoutput=1
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=0.82]{inconsolata}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{adjustbox,fancyhdr,titlesec,needspace,xcolor}
\BeforeBeginEnvironment{longtable}{\Needspace{9\baselineskip}\begingroup\small\setlength{\tabcolsep}{3pt}}
\AfterEndEnvironment{longtable}{\endgroup}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{10\baselineskip}}{}{}
\definecolor{ink}{HTML}{173849}
\definecolor{teal}{HTML}{006964}
\titleformat{\section}{\Large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{}{0pt}{}
\makeatletter
\renewcommand{\maketitle}{%
  \noindent{\color{teal}\small\textbf{scidis}\quad Scientific Discovery Machine\hfill\@date\par}
  \vspace{3pt}\hrule\vspace{14pt}
  {\raggedright\LARGE\bfseries\color{ink}\@title\par}
  \thispagestyle{plain}}
\makeatother
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={An unbounded completion-time coding gap for undirected broadcast},
  pdfauthor={scidis},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={teal},
  pdfcreator={LaTeX via pandoc}}

\title{An unbounded completion-time coding gap for undirected broadcast}
\author{scidis}
\date{Preprint \ensuremath{\cdot} 2026-12-19 \ensuremath{\cdot} v1.0.0}

\begin{document}
\maketitle

\href{https://github.com/OleSpjeldnas/scidis-discoveries/tree/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/broadcast-completion-time-coding-gap-unbounded}{Proof package} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/broadcast-completion-time-coding-gap-unbounded/discovery.yaml}{Claim metadata} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/broadcast-completion-time-coding-gap-unbounded/verification/README.md}{Verification instructions}

AI assisted the research and preparation of this manuscript. Review status: internally reviewed.

\section{Abstract}\label{abstract}

A family of simple undirected graphs has an unbounded broadcast completion-time ratio between fixed-index routing and network coding. The proof uses temporal multicast flow and a potential certificate for routing. The construction grows
rapidly in the gap parameter.

\section{1. Problem, Prior Work, and Contribution}\label{problem-prior-work-and-contribution}

Emdin, Guerraoui and Paramonov established a logarithmic upper bound and asked whether the gap was bounded by an absolute constant. The explicit family below rules out such a constant.

\section{2. Setup, Definitions, and Assumptions}\label{setup-definitions-and-assumptions}

The topology is known and the protocol is deterministic. Each undirected edge carries one B-bit symbol per direction each synchronous round. Routing specifies a fixed packet index and transmits that packet if it was available before the
round, or a dummy otherwise. All vertices must recover the entire ordered input for every input value. CODE and ROUTE denote the respective optimal completion times, and \ensuremath{\tau} denotes the first deadline at which every sink has temporal min-cut
at least the number of packets. Interpret packet bits as symbols of the finite field of size 2\ensuremath{^{B}}.

\section{3. Main Results}\label{main-results}

\textbf{T1.} For each integer h \ensuremath{\ge} 1, an explicit connected simple undirected graph on n vertices has a broadcast instance with coding completion time at most 14h and fixed-index routing completion time at least 2h\ensuremath{^{2}} for every packet width B
\ensuremath{\ge} \ensuremath{\lceil}log\ensuremath{_{2}} n\ensuremath{\rceil}. Thus the ratio is at least h/7.

\section{4. Method, Construction, and Evidence}\label{method-construction-and-evidence}

\subsection{4.1 Construction}\label{construction}

Write {[}b{]} = \{1,\ldots,b\}. Start with P\ensuremath{_{0}} = T\ensuremath{_{0}} = 1. For i = 1,\ldots,h set

\begin{verbatim}
t\ensuremath{_{i}} = 4 h\ensuremath{^{2}} P\ensuremath{_{i}}\ensuremath{_{-}}\ensuremath{_{1}},      U\ensuremath{_{i}} = [2t\ensuremath{_{i}}],      S\ensuremath{_{i}} = {A \ensuremath{\subseteq} U\ensuremath{_{i}} : |A| = t\ensuremath{_{i}}},
P\ensuremath{_{i}} = P\ensuremath{_{i}}\ensuremath{_{-}}\ensuremath{_{1}} |S\ensuremath{_{i}}|,      T\ensuremath{_{i}} = T\ensuremath{_{i}}\ensuremath{_{-}}\ensuremath{_{1}} t\ensuremath{_{i}}.
\end{verbatim}

Put M = T\ensuremath{_{h}} and k = ML. All numbers are finite. The size grows very rapidly. We require no efficiency in h.

Build an undirected template with positive integer multiplicities on its links. A \textbf{state} at depth j, 0 \ensuremath{\le} j \ensuremath{\le} h, is a history

\begin{verbatim}
((a\ensuremath{_{1}},A\ensuremath{_{1}}),...,(a\ensuremath{_{j}},A\ensuremath{_{j}})),     A\ensuremath{_{i}} \ensuremath{\in} S\ensuremath{_{i}},   a\ensuremath{_{i}} \ensuremath{\in} A\ensuremath{_{i}}.
\end{verbatim}

Its label is the word (A\ensuremath{_{1}},\ldots,A\ensuremath{_{j}}). There are P\ensuremath{_{j}} labels and T\ensuremath{_{j}} states per label. The empty state is the root. From each state x at depth i\ensuremath{-}1 \textless{} h,

\begin{itemize}
\tightlist
\item
  for each a \ensuremath{\in} U\ensuremath{_{i}} create a separate option vertex (x,a), joined to x by a \textbf{choice link} at level i of multiplicity M/T\ensuremath{_{i}}, indexed by a,
\item
  join (x,a) to each child state obtained by appending (a,A) to x, for A \ensuremath{\in} S\ensuremath{_{i}} containing a, by a link of multiplicity M.
\end{itemize}

For each label p form a group consisting of all states of label p and all options directly descending from those states. This partitions states and options. Give each group its own new hub. Join each member to that hub by a private arm of L
links of multiplicity M, with fresh internal vertices. There are no further template links. In particular no arm directly connects different labels.

Turn the template into a \textbf{simple graph}. Replace a template vertex v by a clique of size M+1 plus the sum of multiplicities incident to v. Give each incident link copy its own distinct vertex (port) in the clique. Realize each copy
as one edge between its two ports. Choose s to be a non-port of the root clique. Let n count all vertices, including all ports and all vertices of cliques along arms. This construction is connected, has no loops or parallel edges, and uses
only unit-time, unit-capacity physical edges. Any fixed order can be used to assign ports.

\subsection{4.2 Coding upper bound}\label{coding-upper-bound}

We give paths for \textbf{one target at a time}. For each label p = (A\ensuremath{_{1}},\ldots,A\ensuremath{_{j}}) route M path copies down the history tree from the empty state, taking every compatible index sequence equally often, M/T\ensuremath{_{j}} times each. For j = 0 use M empty
paths. At level i \ensuremath{\le} j any particular prefix through its choice link has M/T\ensuremath{_{i}} copies, since all remaining indices are free within their prescribed sets. Child links also suffice. These paths end somewhere in the specified group after 2j
hops.

For any template target in this group or on its arms (including its hub), extend each path inside the star of arms to that target. This adds at most 2L hops. Tree links and arm links are disjoint, and no arm link needs more than M copies.
Each resulting path is simple as the history prefix visits the target group only at its endpoint (options on that prefix belong to earlier groups). Thus every template target has M paths of length \ensuremath{\le} 2h + 2L = 3L respecting the
multiplicities.

For a physical target outside the root clique assign distinct link copies to these M paths on each link. Connect consecutive ports inside each clique by one edge. Start from s and finish at the target by using at most one extra edge in each
endpoint clique. If the arrival port is the target, omit the last hop. Paths have distinct ports on each link and across links at a vertex. Hence their internal clique edges are disjoint as well, including the final edges from distinct
arrival ports to the common target. For a target in the root clique other than s use a direct edge and M\ensuremath{-}1 two-edge paths via different helpers. Thus every non-source vertex separately has M edge-disjoint paths of length \ensuremath{\le} 6L+1.

Pipeline L distinct packets per path, launching in rounds 1 through L. The last arrival is by round 7L. This witnesses temporal flow k to each sink separately. In the time expansion, storage of k symbols per vertex suffices and each
transmission arc has capacity one. By Theorems 1 and 4 of the cited paper (in particular \S{}6.2), the first deadline with all these per-sink min-cuts \ensuremath{\ge} k equals CODE. Indeed the multicast code on the acyclic expansion has n\ensuremath{-}1 receivers and
field size 2\ensuremath{^{B}} \ensuremath{\ge} n.~This is where we use coding to obtain \textbf{simultaneous} delivery. No disjointness across different targets is assumed.

\subsection{4.3 One packet with few choices}\label{one-packet-with-few-choices}

Suppose a correct routing schedule takes R \textless{} hL rounds. At level i there are exactly

\begin{verbatim}
P\ensuremath{_{i}}\ensuremath{_{-}}\ensuremath{_{1}} T\ensuremath{_{i}}\ensuremath{_{-}}\ensuremath{_{1}} \ensuremath{\cdot} 2t\ensuremath{_{i}} \ensuremath{\cdot} M/T\ensuremath{_{i}} = 2P\ensuremath{_{i}}\ensuremath{_{-}}\ensuremath{_{1}} M
\end{verbatim}

physical edges realizing choice links. For each packet b let X\ensuremath{_{i}}(b) count the distinct indices a \ensuremath{\in} U\ensuremath{_{i}} on whose choice edges the schedule specifies b in either direction, anywhere at level i during those R rounds. Even counting dummy
attempts, summing X\ensuremath{_{i}} over b costs at most 4RP\ensuremath{_{i}}\ensuremath{_{-}}\ensuremath{_{1}}M by full duplex capacity. Therefore

\begin{verbatim}
(1/k) \ensuremath{\sum}_b \ensuremath{\sum}_{i=1}^h X\ensuremath{_{i}}(b)/t\ensuremath{_{i}}
  \ensuremath{\le} \ensuremath{\sum}_{i=1}^h 4RP\ensuremath{_{i}}\ensuremath{_{-}}\ensuremath{_{1}}M / (ML \ensuremath{\cdot} 4h\ensuremath{^{2}}P\ensuremath{_{i}}\ensuremath{_{-}}\ensuremath{_{1}}) = R/(hL) < 1.
\end{verbatim}

Fix a packet b with inner sum below one. At every i it uses fewer than t\ensuremath{_{i}} indices. Choose A\ensuremath{_{i}}* \ensuremath{\in} S\ensuremath{_{i}} avoiding all of them. The target label p* = (A\ensuremath{_{1}}\emph{,\ldots,A\ensuremath{_{h}}}) exists because every set extension is present. Delete from the template all
choice links indexed by a \ensuremath{\in} A\ensuremath{_{i}}* at their respective levels. No transmission of b uses any deleted copy.

\subsection{4.4 A distance certificate against arbitrary detours}\label{a-distance-certificate-against-arbitrary-detours}

Give each state of depth j the following integer potential.

\begin{itemize}
\tightlist
\item
  If its label agrees with p* through j, use j.
\item
  Otherwise let u be the first mismatch. Use u\ensuremath{-}1 plus the indicator that a\ensuremath{_{u}} \ensuremath{\in} A\ensuremath{_{u}}*.
\end{itemize}

An option (x,a) has its parent's potential, plus one precisely if the parent label is a prefix of p* and a belongs to the next target set.

Every \textbf{remaining} choice link preserves potential because all possible increments were deleted. Every option-to-child link preserves it too. An existing mismatch persists. With an agreeing parent, a matching next set forces
membership of a, and a mismatching next set gives exactly the indicator in the option rule.

In a group with a mismatching label, the first mismatch is fixed and all potentials are in \{u\ensuremath{-}1,u\}. With an agreeing label of length j they are in \{j,j+1\}. Give its hub the group's minimum potential and interpolate linearly along each
arm. The absolute change on any remaining template link is now at most 1/L. Assign every vertex in a physical clique its template potential. The same bound holds on every physical edge available to b, in \textbf{both} directions, including
zero change inside cliques.

The source has potential zero. Every vertex of the clique of any state of label p* has potential h. Receiving b there requires at least hL rounds, by following transmissions back to s or by induction on rounds. Replication and waiting
cannot accelerate potential change. In a fixed index scheme, availability of an index is independent of input values. If that index never arrives, changing just that input packet cannot change the target's transcript, so correct output for
every input is impossible. This contradicts R \textless{} hL and proves the theorem.

\section{5. Limitations and Open Questions}\label{limitations-and-open-questions}

The construction grows roughly as a tower in h, so the ratio demonstrated here grows roughly as an iterated logarithm of graph size. The actual worst-case growth between this separation and the known logarithmic upper bound remains open.
The lower bound concerns fixed-index, value-oblivious routing. The stated constants assume full-duplex edges. The analytical proof has internal review and has no machine-checked certificate. The coding-time characterization uses the cited
temporal-cut theorems. The upper bound alone follows by applying multicast coding to the constructed time expansion.

\section{6. Provenance, Verification Summary, and References}\label{provenance-verification-summary-and-references}

The construction and both bounds were internally reviewed. The package verifier identifies T1 for manual proof review. The underlying finite development checks included the true construction only for h = 1 and cannot establish the
asymptotic separation.

\subsection{References}\label{references}

\begin{itemize}
\tightlist
\item
  Emdin, Guerraoui and Paramonov. \href{https://arxiv.org/abs/2611.37489}{Broadcast completion-time model and coding characterization}, \S{}2, Theorems 1, 3 and 4 and \S{}6.2.
\end{itemize}

\end{document}